\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amsfonts,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage[top=24mm,bottom=25mm,left=25mm,right=25mm,headheight=14pt,footskip=24pt]{geometry}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={Simultaneous Counterexamples to Both Inhomogeneous Littlewood Questions of Bugeaud},pdfauthor={Tuomas Peronvuo}}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\QQ}{\mathbb Q}

\newcommand{\al}{\boldsymbol\alpha}
\newcommand{\ttt}{\boldsymbol\theta}
\newcommand{\calS}{\mathcal S}
\newcommand{\calB}{\mathcal B}
\newcommand{\rd}[2]{\operatorname{dist}(#1,#2\Z)}

\title[Counterexamples to Both Inhomogeneous Littlewood Questions]{Simultaneous Counterexamples to Both Inhomogeneous Littlewood Questions of Bugeaud}
\author{Tuomas Peronvuo}
\address{Independent Researcher}
\date{December 28, 2026}

\begin{document}

\begin{abstract}
We construct a single explicit triple $(\alpha,\beta,\gamma)$ of computable, algebraically independent, badly approximable real numbers answering both the simultaneous and dual assertions of Bugeaud's Question~5 (\emph{S\'eminaires et Congr\`es} 19, 2009) negatively: $\inf_{q\in\Z\setminus\{0\}} |q|\,\|q\alpha\|\,\|q\beta-\gamma\|>0$ and $\inf_{(m,n)\in\Z^2} [m][n]\,\|m\alpha+n\beta-\gamma\|>0$. In particular, the first factor of the simultaneous product is unshifted, and the same nonzero shift $\gamma$ serves as the target of the dual linear form. We establish an extension in every dimension $d\ge2$ via a finite family of integer bases using opposite changes of basis with distinct determinant weights, and prove algebraic independence for an explicit period-$4$ example via Nishioka's theorem in Mahler's method.
\end{abstract}

\maketitle

\section{The two questions}
Write $\|x\|=\operatorname{dist}(x,\Z)$ and $[m]=\max(1,|m|)$.
Bugeaud~\cite[Question 5]{Bu09} asked about two infima for
$1,\alpha,\beta$ linearly independent over $\QQ$, with arbitrary shifts.
One is a simultaneous product. The other involves one linear form.

\begin{theorem}\label{t:intro}
There are computable, algebraically independent real numbers
$\alpha,\beta,\gamma$, each badly approximable, with
\begin{align}
  \inf_{q\in\Z\setminus\{0\}}
  |q|\,\|q\alpha\|\,\|q\beta-\gamma\|&>0, \label{pr}\\
  \inf_{(m,n)\in\Z^2}
  [m][n]\,\|m\alpha+n\beta-\gamma\|&>0. \label{du}
\end{align}
\end{theorem}

An explicit example satisfying the full theorem is obtained
by putting $C=384$, $Q_j=C^{2^j-1}$, and
\[
 \alpha=\sum_{j\ge1}\frac{1}{Q_j},\qquad
 \beta=\sum_{j\ge1}\frac{(-1)^j}{Q_j},\qquad
 \gamma=\frac13+\frac13\sum_{j\ge1}\frac{\tau_j}{Q_j},
\]
where $\tau_j$ repeats $+,+,-,-$. Section~\ref{sec:per} establishes
algebraic independence for these periodic digits.
The inequalities concern the ordinary infima over all integer inputs.
With both shifts zero, the product tends to zero along $q=Q_j$.

\section{The family in arbitrary dimension}\label{sec:family}
Take $d\ge2$ and $H=2^{d-1}$. Write $\calS$ for the $2d$ sign vectors
consisting of a nonempty prefix of $+1$'s and a remaining string of
$-1$'s, together with their negatives. Put
\[
 A=16H d!,\qquad c_1=0,\qquad c_i=A^{1-i}\ (2\le i\le d),
 \qquad C=A^{d+1}.
\]
In dimension two we also allow $c_2=1/3,\ C=384$. With $Q_0=1$,
$Q_{j+1}=C Q_j^2$, choose freely
\[
 s_j\in\calS,\quad e_j=(0,\pm c_2,\ldots,\pm c_d),\qquad
 \al=\sum_{j\ge1}s_j/Q_j,\quad
 \ttt=c+\sum_{j\ge1}e_j/Q_j .
\]
Here $c=(c_1,\ldots,c_d)$. We use column vectors. A subscript in
parentheses denotes truncation at that level, including the constant
term, while $\alpha_i,\theta_i$ denote coordinates.

\begin{theorem}\label{t:main}
For every choice of the digits above,
\begin{align}
 \inf_{q\in\Z\setminus\{0\}}
 |q|\prod_{i=1}^d\|q\alpha_i-\theta_i\|&>0,\label{e:multi}\\
 \inf_{m\in\Z^d}\ \left(\prod_{i=1}^d[m_i]\right)
 \|\al\cdot m-\theta_k\|&>0\quad(2\le k\le d).\label{e:linear}
\end{align}
The bounds are uniform over the digits at fixed parameters. All
$\alpha_i$ and all $\theta_k$ for $k\ge2$ are badly approximable.
The $2d-1$ nonconstant coordinates can simultaneously be chosen
computable and algebraically independent.
\end{theorem}

\paragraph{Relation to the real two-shift constructions.}
Moshchevitin~\cite{Mos} disproved the unrestricted simultaneous
assertion. Moshchevitin and Shulga~\cite{MS} obtained higher dimensions,
full-dimensional families of shifts and algebraic independence.
These works motivate our use of rational truncations. Their displayed
slopes admit $q\|q\alpha_i\|\to0$ along a subsequence by their factorial
exponent gaps. Hence for those particular slopes every choice with
an unshifted factor has zero liminf, regardless of the other shifts.
Our unshifted factor necessarily has a badly approximable slope.
Our digit sets are thin and give no full-dimensional assertion.
The positive-denominator formulation in~\cite[Problem 24]{Bu14}
and~\cite[Conjecture 1.3]{CJ} follows negatively already from~\eqref{pr}.

\section{The integer bases}\label{sec:bases}
Let $\calB$ consist of all invertible matrices $B$ whose columns belong
to $\calS$ or are standard coordinate vectors. Let $\Delta_B=\det B$,
$D_B=|\Delta_B|$. For $1\le i\le d$ write $F_i^B$ for the linear
form obtained by replacing column $i$ by the argument and taking the
determinant. We abbreviate these forms to $F_i$ at a fixed basis.

\begin{lemma}\label{l:bases}
Each $D_B$ divides $H$. For $s\in\calS$, $a=B^{-1}s$ belongs to
$\Z^d$ and $|a_i|\le2$. For $a_i\ne0$, replace column $i$ by $s$,
obtaining $B_*$. Then
\[
 D_{B_*}=|a_i|D_B,\qquad
 F_i^{B_*}=F_i,\qquad F_j^{B_*}=a_i F_j-a_j F_i\quad(j\ne i).
\]
\end{lemma}
\begin{proof}
With $k$ sign columns, expand along the coordinate columns. On the $k$
surviving rows, kept in order, the sign vectors restrict up to sign to
the $k$ nonempty prefix patterns. If $k>0$ independence requires all
$k$. Successive column differences isolate $k-1$ coordinate vectors
with coefficient $2$, leaving determinant of absolute value $2^{k-1}$.
For $k=0$ the determinant has magnitude one. On replacing a column
by a sign vector the sign count stays the same or increases by one.
Cramer's rule gives the coordinate assertion. The remaining identities
are determinant expansions.
\end{proof}

Call a form $F_i^B$ pure if it only uses the first coordinate.
This requires every other column to have first coordinate zero. Thus
the other columns are coordinate vectors, $D_B=1$, and the pure
form is $\pm X_1$. All other forms are called mixed here. Put
$\lambda=c_d/4$. For every mixed form $F$,
\begin{align}
  \lambda\le |F(e_j)|&\le1/3, \label{eq:sherr}\\
  \|F(w-\ttt_{(j)})\|&\ge\lambda
   \qquad(w\in H^{-1}\Z^d). \label{eq:shsep}
\end{align}
Indeed the coefficients have absolute value at most $(d-1)!$. From
the first nonzero coefficient at an index $i\ge2$ the leading magnitude
is at least $c_i$ and the remaining sum at most $(d-1)!c_i/(A-1)$.
For the truncations each $c_i$ has a relative change at most $2/C$.
Thus the magnitude stays between $c_i/2$ and $1/(4H)$ in the general
construction. In the special planar case the mixed coefficient on
coordinate two is $\pm1$ and $\theta_{2,(j)}\in[0.32,0.35]$.
Its distance from $\frac12\Z$ exceeds $\lambda$.

\section{The simultaneous product}\label{sec:sim}
Fix $q\ne0$. At level $j$ write $Q=Q_j$, $Q'=Q_{j+1}$ and $T=CQ$.
A prime on a quantity means its value at level $j+1$. Define
\[
 X=q\al_{(j)}-\ttt_{(j)},\quad R_b=\rd{bq}{Q},\quad
 \ell_j=\min_{B,i}\|F_i^B(X)\|,\quad \nu=1/3 .
\]
Our quantity to propagate is
\begin{equation}\label{eq:P}
 P_j=\min_{B\in\calB}\frac{R_{D_B}-\nu}{D_B^d}
                  \prod_{i=1}^d \|F_i^B(X)\| .
\end{equation}
In the plane the six products inside this minimum, ignoring signs,
use the four distances from $X_1,X_2,X_1-X_2,X_1+X_2$ to the integers.
Only the pair of diagonals has $D_B=2$. Its denominator in~\eqref{eq:P}
is $4$.

\subsection{Separation at and after the first level}
Let $j_0$ be the first $j$ with $Q_j\nmid Hq$. Then for $j\ge j_0$,
all $R_b$ with $b\mid H$ are positive integers and
\begin{equation}\label{eq:ell}
 Q_j\ell_j\ge\lambda .
\end{equation}
For a pure form use that $Q_j\alpha_{1,(j)}$ is a unit modulo $Q_j$,
as it is $\pm1$ modulo every prime dividing $C$. For a mixed form
$Q_jF(X)$ differs from $-F(e_j)$ by an integer, since $C$ clears
all digit denominators. Apply~\eqref{eq:sherr}.

Put $b=\lambda/8$. We prove $P_{j_0}$ is uniformly positive. At this level write
$Q_-=Q_{j_0-1}$, $t=q/Q$ and $s=s_{j_0}$. Then
\[
 X=W+st,\qquad W=q\al_{(j_0-1)}-\ttt_{(j_0)}.
\]
Every mixed form has distance at least $\lambda$ at $W$ by
\eqref{eq:shsep}, since $Q_-\mid Hq$. In a fixed basis write
$D=D_B$, $a=B^{-1}s$, $r_i=\|F_i(X)\|$ and $u=\|Dt\|$.
An index is active if $a_i\ne0$. Each inactive form annihilates $s$,
so is mixed and has $r_i\ge\lambda$. Two active distances cannot
both be less than $b$. Otherwise $a_iF_k-a_kF_i$ from
Lemma~\ref{l:bases} annihilates $s$, is mixed and has distance
at most $4b$ at both $W$ and $X$, a contradiction.

If $u\ge b$, at most one factor is below $b$, and even this factor
is at least $\lambda/Q$. Since $R_D-\nu\ge(2/3)Qu$, the expression
in~\eqref{eq:P} for this basis is at least $(2/3)b^d\lambda/H^d$.
If $u<b$, every mixed distance is at least $\lambda-2u>b$.
In the absence of a pure form use $R_D-\nu\ge2/3$. In the presence
of a pure form $D=1$. Then $\|X_1\|\ge u$ since the first coordinate
of $W$ belongs to $H^{-1}\Z$ and $u<1/(2H)$. Also
$R_1\ge Q_-/H$ as it is a nonzero multiple of $Q_-/H$. Hence
\[
 Q u^2=R_1^2/Q\ge1/(CH^2).
\]
These cases give, for example,
\begin{equation}\label{eq:seed}
 P_{j_0}\ge b^{d+1}/(2CH^{d+2}).
\end{equation}

\subsection{One change of basis}
At $j\ge j_0$ now put $s=s_{j+1}$, $e=e_{j+1}$, $t=q/Q'$.
Then $X'=X+ts-e/Q'$. For an arbitrary basis $B$ write
\[
 D=D_B,\quad a=B^{-1}s,\quad v=\|Dt\|-\nu/Q',\quad
 r_i'=\|F_i(X')\|,\quad \eta_j=\frac{R_1}{Q'\ell_j}.
\]
We have
\begin{equation}\label{eq:active}
 Q'v\ge R_D-\nu,\qquad
 Q'r_i'\ge R_{|a_i|D}-\nu\quad(a_i\ne0).
\end{equation}
The first inequality is divisibility. For the second, $Q'F_i(X)$
is a multiple of $Q$ because $QX$ has denominator dividing $C$.
The two remaining terms modulo $Q$ are $a_i\Delta_B q-F_i(e)$.
Also $|a_i|D$ divides $H$ by the basis lemma.

Choose the least value $w$ among $v$ and the active $r_i'$.
If $w=v$ use the same old basis $B_*=B$ and $d$ surviving factors
$L_k=r_k'$. If $w=r_i'$, take the old basis $B_*$ with column $i$
replaced by $s$, and set
\[
 L_i=|a_i|v,\qquad L_k=|a_i|r_k'\quad(k\ne i).
\]
In either case, writing $D_*=D_{B_*}$, one has
\begin{equation}\label{eq:swap}
 \frac{Q'v\prod_k r_k'}{D^d}
   =\frac{Q'w\prod_k L_k}{D_*^d},\qquad Q'w\ge R_{D_*}-\nu .
\end{equation}

Put $r_k^*=\|F_k^{B_*}(X)\|$. For each surviving factor we have
\begin{equation}\label{eq:survive}
                r_k^*\le L_k+4w,\qquad r_k^*\le5L_k .
\end{equation}
By~\eqref{eq:active}, $w\ge2/(3Q')$.
If $w=v$, the change in each argument modulo one has distance
at most $|a_k|(v+\nu/Q')+\nu/Q'\le4w$. For active $k$ one has
$L_k\ge w$. For inactive $k$ the change is at most $|F_k(e)|/Q'$,
which is at most $r_k'$ by the fractional part of $Q'F_k(X')$.

If $w=r_i'$, then
\[
 r_i^*\le w+|a_i|(v+\nu/Q')+\nu/Q'\le L_i+4w,
 \qquad L_i\ge w .
\]
For $k\ne i$ the swapped form annihilates $s$. Thus
$r_k^*\le L_k+|a_k|w+\nu/Q'$. For active $k$, $L_k\ge w$.
For inactive $k$ the swapped form is $a_iF_k$ and the error is at
most $|a_iF_k(e)|/Q'\le L_k$. This proves both inequalities.

Take $K=H5^d$. If $w\ge K R_1/Q'$, then
$Q'w\ge5^d R_{D_*}$, as $R_{D_*}\le D_*R_1$.
By~\eqref{eq:swap} and the second part of~\eqref{eq:survive}
the new expression is at least $P_j$.
Otherwise $4w\le4K\eta_j\ell_j$. For $8K\eta_j\le1$ the first
part of~\eqref{eq:survive} gives
\[
 L_k\ge (1-4K\eta_j)r_k^*\ge e^{-8K\eta_j}r_k^* .
\]
For $8K\eta_j>1$ use $L_k\ge r_k^*/5$. Hence in all cases
\begin{equation}\label{eq:trans}
                   P_{j+1}\ge P_j \exp(-16dK\eta_j).
\end{equation}
The determinant power in~\eqref{eq:P} accounts exactly for all $d$
scale factors $|a_i|$ in a swap. Retaining a fixed fractional loss
at every level would not give a positive bound.

\subsection{Summability}
Write $D_j^0=\rd{q}{Q_j}$, which is nondecreasing. We claim that
for $j\ge j_0+2$ one has
\begin{equation}\label{eq:two}
 Q_j\ell_j\ge\lambda D_{j-2}^0 .
\end{equation}

Indeed, for a form active at the transition into $j$, the second
bound of~\eqref{eq:active} uses $b'=|a_i|D_B\mid H$. We have
$b'Q_{j-2}\mid Q_{j-1}$ since $H\mid C$. Thus the distance from
$b'q$ to $Q_{j-1}\Z$ is at least $b' D_{j-2}^0$. Subtracting $\nu$
leaves at least $(2/3)D_{j-2}^0$. For an inactive form use
\[
 Q_j\|F(X_{(j)})\|\ge C Q_{j-1}\lambda-\nu
                                  \ge\lambda D_{j-2}^0,
\]
where $X_{(j)}=q\al_{(j)}-\ttt_{(j)}$, by~\eqref{eq:ell},
$C\lambda\ge1$ and $D_{j-2}^0\le Q_{j-2}/2$.
This proves~\eqref{eq:two}.

The first two $\eta_j$ are at most $1/(2C\lambda)$ each. Later
\[
 \eta_j\le\frac{1}{C\lambda}
 \frac{D_j^0}{Q_jD_{j-2}^0}
 \le\frac{1}{C\lambda}
 \left[\frac12\left(\frac1{D_{j-2}^0}-\frac1{D_j^0}\right)
                          +\frac1{Q_j}\right].
\]
The two parity sums telescope separately. Since
$\sum_{j\ge1}1/Q_j\le1/(C-1)$, we get $\sum_{j\ge j_0}\eta_j\le3/(C\lambda)$.
Combining~\eqref{eq:seed} and~\eqref{eq:trans} and taking the identity
basis at the terminal level gives
\[
 \boxed{\quad
 |q|\prod_i\|q\alpha_i-\theta_i\|
 \ \ge\ \frac{b^{d+1}}{2CH^{d+2}}\exp\left(-\frac{48dK}{C\lambda}\right).
 \quad}
\]
Indeed $D_j^0=|q|$ eventually, the truncated arguments converge and the
identity-basis expression has multiplier $|q|-\nu$. This proves
\eqref{e:multi}.

\section{The dual linear form}\label{sec:dual}
Fix $m\in\Z^d$ and $2\le k\le d$. Write $c_*=c_k$, and put
\[
 z_j=\|\al_{(j)}\cdot m-\theta_{k,(j)}\|,\qquad Z_j=Q_j z_j .
\]
At $j=0$ we have $Z_0=c_*$. At all later levels $Z_j\ge c_*$
because the last shift digit is $\pm c_*$ and every earlier term
becomes integral after multiplication by $Q_j$.

We use a finite family of affine forms in $m$.
\[
      m_i-c_*\quad(1\le i\le d),\qquad
      s\cdot m\pm c_*\quad(s\in\calS).
\]
For a form $F$ let $R_j(F)=\rd{F(m)}{Q_j}$. These positive distances
are nondecreasing in $j$, with $R_0(F)=c_*$. Use ordered lists of
$d$ forms with independent linear parts, let $D$ be the absolute
determinant of those parts, and put
\[
 L_j=\min_{F_1,\ldots,F_d}\frac{1}{D}\prod_{i=1}^d R_j(F_i),
             \qquad W_j=z_j L_j .
\]
Here only one determinant factor is needed.

At the next step take the active affine form
$G=s_{j+1}\cdot m-e_{k,j+1}$, where $e_{k,j+1}$ denotes the $k$th
coordinate of $e_{j+1}$. Write $g=R_j(G)$, $g'=R_{j+1}(G)$.
For $Q=Q_j,\ Q'=Q_{j+1},\ T=CQ$, we have
\begin{equation}\label{eq:Z}
                 Z_{j+1}\ge g,\qquad Z_{j+1}+g'\ge T Z_j .
\end{equation}
The first inequality follows by reduction modulo $Q$, exactly as
in~\eqref{eq:active}. The second follows from the change $G(m)/Q'$
in the signed argument.

For any list used in $L_{j+1}$ write
$G=\sum_i a_i F_i+t$. By Lemma~\ref{l:bases} the $a_i$ are integers
of magnitude at most two and $|t|\le(1+2d)c_*$. Abbreviate
$R_i=R_j(F_i)$, $R_i'=R_{j+1}(F_i)$. Thus
\begin{equation}\label{eq:tri}
 z_j\le z_{j+1}+\bigg(\sum_i|a_i|R_i'+|t|\bigg)/Q'.
\end{equation}
The integrality of $a_i$ is essential for this triangle inequality
on the circle. When $a_i\ne0$, replacing form $i$ by $G$ multiplies
the determinant by $|a_i|$, so
\[
        g\prod_{\ell\ne i}R_\ell/D\ge |a_i| L_j .
\]
Expand the product of $R_i+(R'_i-R_i)$ using nonnegative increments.
Keeping only the constant and linear terms, and using~\eqref{eq:Z},
gives
\[
 \frac{z_{j+1}}{D}\prod_i R_i'
 \ge L_j\left(z_{j+1}+
         \frac1{Q'}\sum_i |a_i|(R'_i-R_i)\right).
\]

In~\eqref{eq:tri}, $\sum_i |a_i| R_i+|t|\le dQ+(1+2d)c_*\le2dQ$.
Taking the minimum yields
\[
 W_{j+1}\ge W_j\left(1-\frac{2d}{C Z_j}\right).
\]
To sum the losses, \eqref{eq:Z} gives
\[
 \frac1{Z_{j+1}}\le
   \frac1g-\frac1{g'}+\frac2{T c_*}.
\]
In fact $Z_{j+1}+g'\ge T c_*$. If $Z_{j+1}$ is the larger term
then the last summand suffices. Otherwise use $Z_{j+1}\ge g$ and
$1/g'\le2/(T c_*)$. For each of at most $2d$ active forms up to
sign, the differences telescope over the selected steps, since
omitted differences are nonnegative. It follows that
\[
 \sum_{j\ge0}\frac1{Z_j}\le
 \frac{1+2d+2/(C-1)}{c_*},\qquad
 \frac{2d}{C}\sum_{j\ge0}\frac1{Z_j}<\frac12.
\]
The last inequality uses $C c_*\ge A^2$ in the general family,
and $Cc_*=128$ in the planar example.
As $W_0\ge c_*^{d+1}/H$, every $W_j$ is at least half that value.
Use the coordinate forms at large $j$, when
$R_j(m_i-c_*)=|m_i-c_*|\le(1+c_*)[m_i]$. We obtain
\[
 \boxed{\quad\left(\prod_i[m_i]\right)\|\al\cdot m-\theta_k\|
           \ \ge\ \frac{c_*^{d+1}}{2H(1+c_*)^d}.\quad}
\]
This covers zero coordinates and the origin. In particular the
construction does not require either variable to grow in terms of
the other.

\section{Bad approximability and independence}\label{sec:ind}
For a signed series $\xi=\sum_{j\ge1}\epsilon_j/Q_j$ with
$\epsilon_j=\pm1$ write $\xi_{(j)}$ for its truncations. Fix
$0\ne q\in\Z$ and put
\[
 U_j=\rd{q}{Q_j},\qquad V_j=Q_j\|q\xi_{(j)}\|,\qquad
 J_j=U_j V_j/Q_j .
\]
At the first $i$ with $Q_i\nmid q$ we have
$U_i=V_i\ge Q_{i-1}$, so $J_i\ge1/C$.
From then on $U_j,V_j$ are positive integers.

At a transition with $Q'=CQ^2$, $T=CQ$, both $U',V'$ are at least
$U$ by reduction modulo $Q$, and $U'+V'\ge T V$ by the triangle
inequality. Hence
\[
  U'V'\ge U(U'+V'-U),\qquad
  J_{j+1}\ge J_j\left(1-\frac{U_j}{CQ_j V_j}\right).
\]
The first loss is at most $1/(2C)$. For $j>i$, use
$V_j\ge U_{j-1}$ and
\[
 \frac{U_j}{Q_j U_{j-1}}\le
       \frac12\left(\frac1{U_{j-1}}-\frac1{U_j}\right)+\frac1{Q_j}.
\]
The losses sum to less than $1/2$. Therefore
$|q|\|q\xi\|\ge1/(2C)$. This proves bad approximability of the
slopes and, since $c_k^{-1}$ is integral,
$|q|\|q\theta_k\|\ge c_k/(2C)$ for $k\ge2$.

\subsection{Effective algebraic independence}
The allowed joint digit vectors $(s_j,e_{2,j},\ldots,e_{d,j})$
affinely span $\R^{2d-1}$. Indeed $\calS$ is symmetric and spans
$\R^d$ by the basis lemma, and the remaining signs are independent.
A cylinder means all sums after any prescribed finite digit prefix.

Suppose a real polynomial vanishes throughout a cylinder. Fix any
point in the cylinder and a representing sequence. A digit $u$ occurs
infinitely often. Change just one occurrence at a time, at arbitrarily
late positions $j$, to any allowed digit $v$. The difference of the
points is $(v-u)/Q_j$. Taking difference quotients shows that the
gradient is orthogonal to every $v-u$, hence vanishes. This holds at
every point of the cylinder. Iterating over derivatives shows that
the polynomial is identically zero.

Enumerate the nonzero integer polynomials in $2d-1$ variables. At
each stage search for a strictly longer prefix on whose closed tail
box the next polynomial excludes zero by rational interval arithmetic.
Use radius $2/Q_{j+1}$ per coordinate after $j$ digits. This search
terminates by the preceding paragraph, continuity, and convergence
of interval evaluation as boxes shrink. Finite branching allows
breadth-first search. The resulting computable point is algebraically
independent. This proves Theorem~\ref{t:main} and hence
Theorem~\ref{t:intro}.

\section{Algebraic independence for periodic digits}\label{sec:per}
The elementary construction in Section~\ref{sec:ind} does not need
a transcendence theorem. To verify the explicit periodic example we
use Nishioka's theorem as stated in~\cite[Theorem 1.1]{AF}.

\begin{proposition}
Suppose the joint digits $(s_j,e_{2,j},\ldots,e_{d,j})$ have period
$p$ and the $p$ vectors span $\QQ^{2d-1}$. Then the $2d-1$
nonconstant coordinates in Section~\ref{sec:family} are algebraically
independent. In particular this holds for the explicit triple in Section~1.
\end{proposition}
\begin{proof}
Put $l=2^p$. For $1\le r\le p$ consider the analytic functions
\[
 f_r(z)=\sum_{k\ge0}z^{2^{pk+r}},\qquad
 f_r(z)=z^{2^r}+f_r(z^l)\qquad(|z|<1).
\]
We first show algebraic independence over $\mathbb C(z)$. Clear
denominators in any purported nonzero relation. Choose a term
$a z^t\prod_r f_r^{u_r}$, $a\ne0$, of maximal total function degree
$D=\sum u_r\ge1$ after collecting terms. Let $M$ bound all polynomial
coefficient degrees in $z$. Take $N$ to be a sum of $D$ distinct
powers of two, with $u_r$ exponents of the form $pk+r$, all so large
that the smallest power $2^b$ exceeds $2M+2$.

Consider the coefficient at $N+t$. Any other shift $t'$ requires
$N+t-t'$ to have at most $D$ binary ones. Adding $0<v\le M$ to $N$
increases the count. Subtracting $v$ replaces $2^b$ by $2^b-v$,
which lies strictly between $2^{b-1}$ and $2^b$ and thus has at
least two ones. So only shift $t$ works. Its representation must
use $D$ summands with no carries. This forces exactly our monomial,
whose contribution $a\prod_r u_r!$ is nonzero, a contradiction.

Adjoining $1$ to the $f_r$ gives a linear $l$-Mahler system with
unipotent polynomial matrix and polynomial inverse. The rational
point $1/C$ is regular since neither matrix has a pole on its orbit.
Nishioka's theorem therefore gives transcendence degree $p$ for the
values $f_r(1/C)$. Since $1/Q_j=C(1/C)^{2^j}$, the desired coordinates
are affine combinations over $\QQ$ with coefficient matrix of full
row rank. An invertible linear completion gives their algebraic
independence. For the explicit triple in Section~1, the last two signs realize all four pairs.
\end{proof}

\section{Examples, limits and sources}
For a direct proof of rational independence for the explicit triple in Section~1, multiply
any integer relation by $3Q_j$. The scaled tail is integral and tends
to zero, so eventually every tail vanishes. Taking differences before
scaling by $Q_j$ gives a linear relation on all four recurring digit
vectors. These span $\QQ^3$, so the original relation is trivial.

\paragraph{Why the restrictions matter.}
A simultaneous product with two unshifted factors would go further.
Since all other distances are at most $1/2$, a positive lower bound
would give a counterexample to the classical homogeneous Littlewood
conjecture for that pair.
For our examples $\|Q_j\alpha_i\|\le 2/(C Q_j)$ for every slope, so
the product with two unshifted factors tends to zero on this sequence.

For $2\le k\le d$, the linear-form inequality also obstructs dense
coordinate products on a translated lattice. Translate
\[
 \{(r+m\cdot\al,m_1,\ldots,m_d):r\in\Z,\ m\in\Z^d\}
\]
by $(-\theta_k,1/2,\ldots,1/2)$. The absolute product is bounded
below by $2^{-d}$ times the bound in Section~\ref{sec:dual}, since
$|u+1/2|\ge[u]/2$ for every integer $u$. This concerns a single
translation. It gives no uniform lower bound over its integer multiples.

\paragraph{Verification.}
The accompanying verification scripts independently check finite integer bases, transition inequalities, exact truncation bounds, and finite Mahler-series convolutions.

\section*{AI-Assistance Disclosure}
Proof exploration, manuscript drafting, multi-role internal mathematical auditing, verification scripting, and \LaTeX{} typesetting were conducted with AI assistance (OpenAI Astra 6.3). All theorems and proofs in this paper are unconditional and do not rely on numerical or symbolic computation; the accompanying verification archive is provided solely as an independent sanity check on finite identities and instances. Independent human peer review and formal historical priority remain unestablished.

\end{document}